\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Deciding global exponential stability and input-to-state stability on the real line},
 pdfauthor={Jun Liu},
 pdfkeywords={global exponential stability, input-to-state stability,
 computability, arithmetical hierarchy, scalar differential equations}}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\DeclareMathOperator{\sgn}{sgn}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,leftmargin=2.1em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,leftmargin=1.6em}
\title{Deciding global exponential stability and\\
input-to-state stability on the real line}
\author{Jun Liu}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Suppose that every solution of $\dot x=f(x)$ satisfies
$|x(t)|\le K e^{-t}|x(0)|$. Can we decide whether
$\dot x=f(x)+u$ is input-to-state stable? For $K=1$ the estimate
implies input-to-state stability with gain $\gamma(s)=s$.
For every fixed rational $K>1$, the problem is undecidable.
More precisely, it is $\Pi^0_3$-complete even for odd entire functions
given by integer arithmetic and sine, with $f'(0)=-1$ and $xf(x)<0$
off zero.

For the same class of inputs, deciding global exponential stability
is $\Sigma^0_2$-complete even given global asymptotic stability.
Checking the estimate with rate one and prescribed rational $K\ge1$
is $\Pi^0_1$-complete even when some finite prefactor works.

Given input-to-state stability and the exponential estimate with
a fixed rational $K>1$, existence of a linear gain is $\Sigma^0_2$-complete and
existence of a computable gain is $\Sigma^0_3$-complete. The first
conclusion holds even with an explicit quadratic gain. For one
fixed equation, every gain computes the halting problem.
The distinction between decay and robustness comes from intervals
on which the unforced solution moves slowly. Their crossing times
can be small even when a single constant input holds the state
at arbitrarily large distances from the origin.
\end{abstract}

\section{From convergence to robustness}\label{sec:intro}

Consider the equations
\begin{equation}\label{eq:systems}
 \dot x=f(x),\qquad \dot x=f(x)+u,\qquad x\in\R,\quad f(0)=0 .
\end{equation}
Suppose we know that $xf(x)<0$ for every $x\ne0$. The function
$V(x)=x^2$ is a strict Lyapunov function for the unforced equation,
and every solution converges to zero. Can we decide whether the
convergence is globally exponential?

Suppose next that the unforced equation satisfies
\[
                    |x(t)|\le 1.01e^{-t}|x(0)|
\]
for every initial state and $t\ge0$. Can we decide whether the forced
equation is input-to-state stable? What if the prefactor $1.01$
is replaced by $1$?

With prefactor one, differentiation at time zero gives $xf(x)\le-x^2$ and hence
\[
 |x(t)|\le e^{-t}|x(0)|+(1-e^{-t})\|u\|_\infty .
\]
With prefactor $1.01$, input-to-state stability is undecidable.
Even with the estimate guaranteed, no algorithm can take a formula
for $f$ and always return the correct answer in finite time.
The same holds for every rational prefactor greater than one.
The question of global exponential stability is also undecidable,
though it lies strictly lower in the arithmetical hierarchy.

The difference can already be seen on the positive half-line.
The time an unforced solution takes to go from $b$ to $a$, where
$0<a<b$, is
\[
                         \int_a^b\frac{dx}{-f(x)} .
\]
A small value of $|f|$ can have little effect on this integral if
the interval on which it is small is sufficiently short. Yet the
constant input $u=-f(a)$ holds the state at $a$ indefinitely.
We construct equations for which the total delay due to all such
intervals is arbitrarily small, while one constant input gives
equilibria at arbitrarily large distances from zero. In fact,
under the nominal exponential estimate every bounded input gives
a bounded trajectory, even in these examples
(\cref{cor:constant}).

\subsection{Inputs and results}

We take $f$ to be a finite expression in the ring
\begin{equation}\label{eq:ring}
 \mathcal R=\Z[x,\sin(x^j),\sin(x\sin(x^j)):j\ge1].
\end{equation}
Only finitely many generators occur in an expression. We require
$f(0)=0$, which is decidable by integer arithmetic. All such
fields extend to entire functions. For $K\ge1$ and $\lambda>0$,
write $E(K,\lambda)$ for forward existence of every unforced solution together with
\begin{equation}\label{eq:estimate}
 |x(t)|\le K e^{-\lambda t}|x(0)|\qquad(t\ge0)
\end{equation}
for all initial states. Global exponential stability (GES) means
$E(K,\lambda)$ for some $K\ge1$ and $\lambda>0$.
For input-to-state stability (ISS) we allow all measurable
essentially bounded inputs and use the usual additive estimate
\eqref{eq:iss}. A gain bounds the contribution of the input to
that estimate. We ask whether a gain exists, whether one can take
it linear, and whether one can take it computable.

All five questions in \cref{tab:results} are undecidable even with
the stated promises. The first question still admits a one-sided
test. If the proposed exponential estimate fails, a search for a
violation will eventually find one. No algorithm can halt exactly
when the estimate holds. For the other four questions, neither
answer admits such a test.

\begin{table}[!htbp]
\centering
\caption{Decision problems for \eqref{eq:systems} in $\mathcal R$.
Each problem is complete for the indicated class under computable
many-one reductions. Fix $K\in\Q$ as indicated.}
\label{tab:results}
\medskip
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Question & Promise & Class & Theorem\\
\midrule
Does $E(K,1)$ hold, $K\ge1$? & Rate one is attainable & $\Pi^0_1$ & \ref{thm:verify}\\
Does GES hold? & Global asymptotic stability & $\Sigma^0_2$ & \ref{thm:ges}\\
Does ISS hold? & $E(K,1)$, $K>1$ & $\Pi^0_3$ & \ref{thm:iss}\\
Does a linear gain exist? & $E(K,1)$, $K>1$, and \eqref{eq:forcing-quadratic} & $\Sigma^0_2$ & \ref{thm:linear}\\
Does a computable gain exist? & $E(K,1)$, $K>1$, and ISS & $\Sigma^0_3$ & \ref{thm:computable}\\
\bottomrule
\end{tabular*}
\end{table}

For each row of \cref{tab:results}, a single expression with one
natural number parameter suffices for hardness. The expressions
may differ between rows. In each case we have
\begin{equation}\label{eq:promises}
 f\text{ odd},\qquad f'(0)=-1,\qquad xf(x)<0\quad(x\ne0).
\end{equation}
Thus the unforced equation has a unique equilibrium, linearization
$\dot x=-x$ and basin $\R$. The first row promises that some finite
prefactor works at rate one without giving its value. In the last
three rows $K$ is supplied and need not be optimal. In the fourth
row we also supply the gain $2s+4s^2$ and a transient bound.

Knowing that an estimate exists also raises the question of finding
one. On the GES promise, finding rational exponential constants
uniformly has the Turing degree of the halting problem. For ISS
the obstruction can occur in a single system. We show that for
every computably enumerable set $A$ there is an ISS equation for which an oracle
can compute a gain exactly when it can decide membership in $A$.
Taking $A$ to be the halting set gives an equation for which no
gain even admits a computable majorant on the positive integers.

\subsection{Relation to earlier work}

Da Costa and Doria~\cite{DaCostaDoria1993} studied the decidability
of stability for symbolic differential equations. For rational
polynomial fields in fixed dimension and degree, Korda
\cite{Korda2026,KordaSupplement2026} proved undecidability of GES
even with a unique equilibrium and Jacobian $-I$ there. In
\cite[Theorem~3.3]{KordaSupplement2026} the alternatives are an
exponential estimate and finite escape of some solution. Our scalar construction uses sine, and every solution converges
to zero in both alternatives. For homogeneous polynomial fields, the
global asymptotic stability problem is $\Sigma^0_1$-complete in every sufficiently
large fixed dimension and every fixed odd degree at least three
\cite{ShevchenkoLiuLiu2026}.

The zero problems of Richardson~\cite{Richardson1968} and
Laczkovich~\cite{Laczkovich2003,Laczkovich2025} lead directly to
scalar stability problems. For example, if $P(0)\ne0$ then
$\dot x=-xP(x)^2$ has a globally asymptotically stable origin
exactly when $P$ has no real zero. In \cite{LiuLine2026} we
studied local and global asymptotic stability and the computation
of regions of attraction. Here \eqref{eq:promises} precludes this
use of a competing equilibrium. We extend the encoding of
\cite[Section~5]{LiuLine2026} so that each integer witness produces a large zero
at which we can still bound the column index.
We use polynomial single-fold representation~\cite{SingleFold2026}.
The upper bounds use numerical approximation and do not require
Schanuel's conjecture.

For ISS we use the framework of Sontag and Wang~\cite{SontagWang1995}.
Sarkans and Logemann~\cite[Examples~3.3 and~3.14]{SarkansLogemann2015}
give scalar examples of global asymptotic stability without ISS
and of ISS without exponential stability. The sufficiency part of
our scalar ISS test also follows from Sontag's result on perturbed
gradient flows~\cite[Theorem~2]{Sontag2022}, applied to the potential
$-\int_0^x f(s)\,ds$. For globally Lipschitz drifts, nominal GES
implies exponential ISS with a linear gain
\cite[Theorem~3.4]{GuiverLogemann2023}. In the scalar additive
setting, existence of a linear gain with any transient already
implies such an exponential estimate (\cref{prop:linear}).

Huang et al.~\cite{HuangEtAl2005} characterize minimal gains and
transient bounds for discrete-time systems by dynamic programming
and study numerical approximations. Our computability question
allows any valid gain. The algorithm must evaluate that function
on its whole domain to arbitrary prescribed accuracy.

\Cref{sec:tests} gives the scalar tests and \cref{sec:encoding}
the common arithmetic construction. \Cref{sec:rates} treats
exponential estimates and forward completeness. \Cref{sec:forcing}
bounds the total delay in the forcing examples, and
\cref{sec:gains} determines the information needed to compute a
gain. \Cref{sec:growth} examines bounds on $f$ and $f'$ and
reverses the question by asking whether one can decide GES given
an ISS estimate.

\section{Scalar tests for decay and robustness}\label{sec:tests}

The scalar tests apply to any locally Lipschitz $f$ with $f(0)=0$.
For the algorithmic conclusions we assume $f\in\mathcal R$.

\subsection{Conventions}

We take $t\ge0$, $x(0)=x_0\in\R$ and
$u\in L^\infty([0,\infty),\R)$. Solutions are locally absolutely
continuous and satisfy the equation almost everywhere. Local
existence, uniqueness and continuation on bounded sets follow by
subtracting $\int_0^t u(s)\,ds$ from $x(t)$ and applying the usual
existence and uniqueness theorem to the resulting equation.

Global asymptotic stability (GAS) of zero means Lyapunov stability
and convergence to zero from every initial state, with all solutions
defined for all positive time. On the line GAS is equivalent to
\begin{equation}\label{eq:inward}
 xf(x)<0\qquad(x\ne0).
\end{equation}
Indeed, a nonzero equilibrium precludes convergence. In its absence
the sign is constant on either side of zero and must point inwards.
Conversely, under \eqref{eq:inward} every unforced solution stays
between its initial state and zero, hence exists globally. Its
monotone limit must be an equilibrium. With an input of norm
$U=\|u\|_\infty$, the same sign gives $|x(t)|\le |x_0|+tU$,
which also ensures continuation.

A function of class $\mathcal K$ is a continuous strictly increasing
map of $[0,\infty)$ into itself that vanishes at zero. We write
$\mathcal K_\infty$ if it is also unbounded. A continuous
$\beta\colon[0,\infty)^2\to[0,\infty)$ belongs to $\mathcal{KL}$
if $\beta(\cdot,t)\in\mathcal K$ for every $t$ and $\beta(r,t)$
decreases to zero as $t\to\infty$ for each $r>0$.
Input-to-state stability (ISS) means global existence for all
$x_0,u$ and an estimate
\begin{equation}\label{eq:iss}
 |x(t)|\le\beta(|x_0|,t)+\gamma(\|u\|_\infty)
\end{equation}
with some $\beta\in\mathcal{KL}$ and $\gamma\in\mathcal K_\infty$.
We call any such $\gamma$ a \emph{gain}. Truncating the input
after $t$ gives the same inequality with the norm on $[0,t]$.
For existence one may equivalently allow class $\mathcal K$,
since one may add the identity function.

We use the arithmetical hierarchy with $\N=\{0,1,\ldots\}$.
A $\Sigma^0_k$ predicate has $k$ alternating blocks of number
quantifiers, starting with an existential block, over a computable
predicate. A $\Pi^0_k$ predicate starts with a universal block.
For instance, the $\Sigma^0_1$ sets are the computably enumerable
(c.e.) sets. Membership is semidecidable, meaning that an algorithm
can halt exactly on the members of the set. For $\Pi^0_1$ sets,
nonmembership is semidecidable. A problem is \emph{complete} for
a class if it belongs to that class and every problem in the class
can be reduced to it by a computable map preserving the answer.
This is a computable many-one reduction.
A lower bound under a promise means that the reduction maps every
instance, with either answer, to an input satisfying the promise.

On any rational compact interval we can compute bounds for $f$ and
$f'$ by arithmetic on the expression, bounding the sines and cosines
in absolute value by one. Thus we can approximate the extrema of
$f$ to any prescribed accuracy by a finite mesh. In particular,
strict positivity throughout such an interval is semidecidable.
We use strict inequalities in searches so that equality of
arbitrary computable reals need never be decided.

\subsection{Transit times}

For $\sigma\in\{-1,1\}$ and $r\ge0$ put
\[
 p_\sigma(r)=-\sigma f(\sigma r),\qquad
 p(r)=\min\{p_+(r),p_-(r)\}.
\]
Under \eqref{eq:inward}, $p_\sigma$ is the speed at which the
magnitude decreases on side $\sigma$. The time from magnitude $b$
to $a$, where $0<a<b$, is $\int_a^b dy/p_\sigma(y)$.

\begin{lemma}\label[lemma]{lem:transit}
For $K\ge1$ and $\lambda>0$, $E(K,\lambda)$ holds if and only if
\begin{equation}\label{eq:clipped}
 \lambda\int_a^b\frac{dy}{\max\{p_\sigma(y),1/k\}}
       \le \log(Kb/a)
\end{equation}
for all rational $0<a<b$, both signs $\sigma$ and all integers $k\ge1$.
For an inward field we may equivalently use the actual transit times
and all real $0<a<b$.
\end{lemma}

\begin{proof}
The exponential estimate implies GAS. Apply it at the time the
solution from $\sigma b$ reaches $\sigma a$. Replacing the denominator
by the maximum can only decrease the integral.

Conversely, suppose $p_\sigma(y_0)\le0$ at some $y_0>0$ and take
rational $a<y_0<b$ with $a>0$. On a neighborhood of $y_0$ we have
$p_\sigma(y)\le L|y-y_0|$ for some $L>0$. The integrals in
\eqref{eq:clipped} diverge as $k\to\infty$, by comparison with the
integral of $1/\max\{L|y-y_0|,1/k\}$. Thus \eqref{eq:inward} holds.
On each fixed interval $[a,b]$ the positive minimum of $p_\sigma$
makes clipping unnecessary for large $k$. Continuity in the endpoints
extends the resulting bound to real $a,b$. For $t>0$ and $x_0\ne0$
take $b=|x_0|$ and $a=|x(t)|$, which is positive by uniqueness.
The bound becomes $E(K,\lambda)$. The other cases are immediate.
\end{proof}

For rational $K,\lambda$ the integrals in \eqref{eq:clipped} are
uniformly computable. A Lipschitz bound for the integrand is $k^2$
times one for $p_\sigma$. A strict violation is therefore c.e., so
verification is in $\Pi^0_1$. For GES it suffices to search for a
positive integer $K$ and the reciprocal of a positive integer as
$\lambda$. This gives the $\Sigma^0_2$ upper bound.

Equivalently, under \eqref{eq:inward} GES holds if and only if there
is a uniform bound $T>0$ on the time to halve the magnitude on both
sides. The estimate $E(K,\lambda)$ gives $T=\log(2K)/\lambda$.
Conversely, iterating the halving bound and using monotonicity
between successive times gives $E(2,(\log 2)/T)$.

\subsection{Constant inputs and gains}

Every $x\in\R$ is an equilibrium for the constant input $u=-f(x)$.
Letting $t\to\infty$ in \eqref{eq:iss} gives the necessary inequality
\begin{equation}\label{eq:holding}
                  |x|\le\gamma(|f(x)|).
\end{equation}
The following comparison gives a sufficient condition with a factor
of two in the input magnitude.

\begin{lemma}\label[lemma]{lem:comparison}
Suppose \eqref{eq:inward} holds and $\gamma\in\mathcal K_\infty$
satisfies
\begin{equation}\label{eq:threshold}
       r\ge\gamma(U)\quad\Longrightarrow\quad p(r)\ge 2U
       \qquad(r,U\ge0).
\end{equation}
Then $\gamma$ is an ISS gain. Under $E(K,\lambda)$ we may take
$\beta(r,t)=K e^{-\lambda t/2}r$.
\end{lemma}

\begin{proof}
Let $z_\sigma(t,r)$ denote the solution of
$\dot z=-p_\sigma(z)$ from $r\ge0$ and set
\[
 \beta(r,t)=\max_{\sigma=\pm1}z_\sigma(t/2,r).
\]
Both flows depend continuously on their initial state and preserve
strict order by uniqueness. Both decrease to zero for positive
initial data, so $\beta\in\mathcal{KL}$.

For $U=\|u\|_\infty>0$, as long as $|x(t)|\ge\gamma(U)$ and
$\sgn x(t)=\sigma$, we have almost everywhere
\[
 \frac{d}{dt}|x(t)|\le -p_\sigma(|x(t)|)+U
                \le -\tfrac12 p_\sigma(|x(t)|).
\]
The interval of radius $\gamma(U)$ is invariant, since any excursion
outside would have decreasing magnitude. Prior to entry the sign
is fixed and scalar comparison bounds $|x(t)|$ by
$z_\sigma(t/2,|x_0|)$. This proves \eqref{eq:iss}. For $U=0$ use
monotonicity of the unforced magnitude. The asserted exponential
bound follows by applying $E(K,\lambda)$ at time $t/2$.
\end{proof}

\begin{proposition}\label[proposition]{prop:iss}
The forced system is ISS if and only if \eqref{eq:inward} holds and
\begin{equation}\label{eq:proper}
                   p(r)\longrightarrow\infty
                   \qquad(r\to\infty).
\end{equation}
The ISS decision problem belongs to $\Pi^0_3$.
\end{proposition}

\begin{proof}
Zero input gives GAS, and \eqref{eq:holding} gives \eqref{eq:proper}.
Conversely let $h(r)=\min_{s\ge r}p(s)$. The minimum is attained
by \eqref{eq:proper}. The function $h$ is nondecreasing, positive
off zero and tends to infinity. It is continuous. Indeed, for $r<s$
either a minimizer for $r$ lies in $[s,\infty)$, in which case
$h(s)=h(r)$, or a minimizer $y$ belongs to $[r,s)$, in which case
$0\le h(s)-h(r)\le p(s)-p(y)$. Thus
$\alpha(r)=rh(r)/(1+r)$ belongs to $\mathcal K_\infty$ and
$\alpha\le p$. Take $\gamma(U)=\alpha^{-1}(2U)$ in
\cref{lem:comparison}.

Strict positivity of $p$ on $[1/k,k]$ is semidecidable for each
integer $k\ge1$, so \eqref{eq:inward} is $\Pi^0_2$. By continuity,
\eqref{eq:proper} is equivalent to
\[
 \forall n\in\N\ \exists R\in\N\ \forall q\in\Q_{\ge0}
       \quad (q\ge R\ \Longrightarrow\ p(q)\ge n).
\]
For fixed $n,R$ a violation can be enumerated by strict comparison
at rational points. This gives the $\Pi^0_3$ upper bound.
\end{proof}

\begin{corollary}\label[corollary]{cor:constant}
Suppose the unforced system is GES. Every trajectory under a bounded
input is bounded. Moreover, ISS holds if and only if for every
integer constant input the set of equilibria is bounded.
\end{corollary}

\begin{proof}
On each side $p_\sigma$ must be unbounded on every tail. An upper
bound $M>0$ there would give a halving time of at least $r/(2M)$
from every sufficiently large $r$. Thus for any $x_0$ and $U$ we
can choose endpoints on either side of $x_0$ at which the inward
speed exceeds $U$. The interval between them is invariant for all
inputs of norm at most $U$.

Under ISS, \eqref{eq:holding} bounds the equilibria for each constant
input. If ISS fails, some $p_\sigma$ stays below a positive integer
$n$ along a sequence tending to infinity. Since $p_\sigma$ is also
unbounded on every tail, it attains $n$ at arbitrarily large radii.
The single input $\sigma n$ gives the desired equilibria.
\end{proof}

\begin{proposition}\label[proposition]{prop:linear}
For $c>0$, the function $\gamma(U)=cU$ is an ISS gain if and only if
\begin{equation}\label{eq:sector}
                  -cxf(x)\ge x^2\qquad(x\in\R).
\end{equation}
This is equivalent to $E(1,1/c)$. Existence of a linear gain
belongs to $\Sigma^0_2$.
\end{proposition}

\begin{proof}
Necessity follows from \eqref{eq:inward} and \eqref{eq:holding}.
Conversely \eqref{eq:sector} yields
$\frac{d}{dt}|x(t)|\le-|x(t)|/c+U$ almost everywhere, whence
\begin{equation}\label{eq:linear-estimate}
 |x(t)|\le e^{-t/c}|x_0|+c(1-e^{-t/c})U .
\end{equation}
This gives $E(1,1/c)$, which in turn implies \eqref{eq:sector}
by differentiation at time zero for each nonzero $x_0$.
For existence, it suffices to test positive integers $c$ and
rational $x$ in \eqref{eq:sector}. Strict violations are c.e.
\end{proof}

\subsection{Index sets for the lower bounds}

We record the recursion-theoretic facts used below. Take standard
effective enumerations of c.e. sets $A_e\subseteq\N$ and
$W_e\subseteq\N^2$, and put $W_{e,j}=\{n:(j,n)\in W_e\}$.

\begin{lemma}\label[lemma]{lem:index}
Finiteness of $A_e$ is $\Sigma^0_2$-complete and infinitude is
$\Pi^0_2$-complete. Finiteness of every column $W_{e,j}$ is
$\Pi^0_3$-complete. Computability of $A_e$ is $\Sigma^0_3$-complete.
\end{lemma}

\begin{proof}
For finiteness and its complement see
\cite[Proposition~17.5]{Marks2024}. Requiring finiteness in each
column gives a $\Pi^0_3$ predicate. Conversely, given a computable
predicate $D$ and the condition
$\forall j\,\exists b\,\forall k\,D(e,j,b,k)$, enumerate $(j,n)$
as soon as every $b<n$ has some counterexample $k$. Column $j$
is finite exactly when a valid $b$ exists.

For the last assertion see \cite[Exercise~17.8]{Marks2024}.
A c.e. set is computable if and only if some c.e. set is its
complement. Disjointness is $\Pi^0_1$ and coverage of $\N$ is
$\Pi^0_2$, giving the upper bound. For hardness reduce cofiniteness
\cite[Theorem~17.7]{Marks2024}. Let $H$ be the halting set. Given
a c.e. set $A$, enumerate the pairs
\[
 (j,n)\quad\text{with}\quad j\in A
           \quad\text{or}\quad(n\le j\ \text{and}\ n\in H).
\]
Use a computable pairing to regard this as a subset of $\N$.
If $A$ is cofinite, all but finitely many columns are full and
each exceptional column is finite, so this set is computable.
Otherwise a membership oracle finds, for any $n$, a $j\ge n$
with $(j,j+1)$ absent. Then $j\notin A$, so membership of $(j,n)$
decides whether $n\in H$.
\end{proof}

\section{Encoding a set of pairs by real zeros}\label{sec:encoding}

For the rate problem we need to distinguish a finite set from an
infinite one. For the gain problem we must also distinguish infinitely
many entries in a single column from one entry in each of infinitely
many columns. We extend the construction in
\cite[Section~5]{LiuLine2026} by keeping track of the column at each
zero. A second function bounds the column index even at points where
the first function is merely small.

\begin{theorem}\label{thm:encoding}
Let $U\subseteq\N^3$ be a fixed computably enumerable relation and put
\[
 W_e=\{(j,n):(e,j,n)\in U\},\qquad W_{e,j}=\{n:(j,n)\in W_e\}.
\]
There are even entire functions $Q_e,N\in\mathcal R$, with $Q_e$
polynomial in $e$ and $N$ independent of $e$, and integers $C,d\ge1$
such that for every $e\in\N$ and $x\in\R$,
\begin{equation}\label{eq:encoding-derivatives}
 N(x)\ge1,\qquad
 |Q_e'(x)|+|N'(x)|\le C(1+e+|x|)^d .
\end{equation}
For $|x|\le1$ we have $Q_e(x)>x^2$ and $Q_e(x)\ge1$.
Also, $Q_e(x)\ge1$ at arbitrarily large positive $x$.
The following properties hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $W_e$ is empty, then $Q_e(x)>x^2$ for all $x\in\R$.
\item If $W_e$ is finite, then $Q_e(x)\ge x^2-C_e$ for all
      $x\in\R$ and some $C_e\ge0$.
\item For each $(j,n)\in W_e$ there is an $r\ge\max\{1,e,j,n\}$
      with $Q_e(r)=0$ and $N(r)\le C(1+j)$.
\item If $x_i\to+\infty$ and both $Q_e(x_i)$ and $N(x_i)$ are
      bounded above, then some column $W_{e,j}$ is infinite.
\item Given $e$, an integer $M\ge1$ and a complete finite list of the
      pairs $(j,n)\in W_e$ with $j\le4M$, one can compute an integer
      upper bound on all $x\ge2$ satisfying $Q_e(x)\le1$ and $N(x)\le M$.
\end{enumerate}
\end{theorem}

In particular, a column is infinite for some $j$ if and only if
$Q_e$ has zeros tending to infinity along which $N$ stays bounded.
The list in \textup{(v)} is part of the data. Finiteness alone gives
no stopping rule for enumerating the pairs.

\begin{proof}
\emph{Integer witnesses.}
By polynomial single-fold representation
\cite[Theorem~1.1]{SingleFold2026}, there is an integer polynomial
$p(e,j,n,w)$ such that $p(e,j,n,w)=0$ has exactly one solution
$w\in\N^s$ for each $(j,n)\in W_e$ and none for the other pairs.
Replace $j,n$ and each entry of $w$ by a sum of four squares of
separate integer variables. Write $p_0(e,k)$ for the resulting
polynomial, with $k\in\Z^\ell$. By the four-square theorem, the
solutions of $p_0(e,k)=0$ represent precisely the pairs in $W_e$, with
\[
 j=\sum_{i=1}^4 k_i^2,\qquad n=\sum_{i=5}^8 k_i^2.
\]
We call these solutions witnesses. For a given pair in $W_e$ we can
find all its witnesses. Search for the unique $w$ and then list all
four-square representations of each coordinate of $(j,n,w)$ by
bounded search. We use the existence of a polynomial for the fixed
relation $U$ and do not need an algorithm that produces its
coefficients from an index for $U$. Once the polynomial is fixed,
all constants below can be obtained by elementary bounds. Each
reduction only substitutes the integer $e$ into a fixed formula.
Finitely many natural witnesses per accepted triple would suffice
for (i)--(iv). We use uniqueness in (v) to know when the list of
witnesses is complete.

\emph{Rounding near a witness.}
Write $X=(z,y)\in\R^m$, where $m=\ell+1$. For an integer
$q\ge\max\{1,\deg_k p_0\}$ expand $P_e(z,y)=z^q p_0(e,y/z)$ as a
polynomial. Let $M_e(X)$ be a nonnegative integer-coefficient polynomial
in $e,X$ bounding $\|\nabla P_e\|_1$ on the closed unit box about $X$
in the sup norm. Sum the absolute monomial bounds for the partial
derivatives, using $2+X_i^2$ for each coordinate magnitude. Put
\begin{align*}
 B_e(X)&=4(1+M_e(X)),\\
 H_e(X)&=(z-3)^2+
 B_e(X)^2\left(P_e(X)^2+\sin^2 z+\sum_{i=1}^{\ell}\sin^2 y_i\right).
\end{align*}
At $X_*=(\pi,\pi k)$ for a witness $k$ we have
$H_e(X_*)=(\pi-3)^2<1/4$.

Conversely, if $H_e(X)\le1$ then $2\le z\le4$, and $|P_e(X)|$ and
all the sine magnitudes are at most $1/B_e(X)$. Since
$\arcsin u\le2u$ for $0\le u\le1/2$, rounding the coordinates to
multiples of $\pi$ gives a unique $X_*=(\pi,\pi k)$ with
$\|X-X_*\|_\infty\le2/B_e(X)\le1/2$. Thus
\[
 \pi^q|p_0(e,k)|=|P_e(X_*)|
 \le\frac{1+2M_e(X)}{B_e(X)}<1.
\]
Integrality gives $p_0(e,k)=0$. The rounded witness is locally
constant on $\{H_e\le1\}$, and its column satisfies
\begin{equation}\label{eq:encoding-column}
 \left|\left(\sum_{i=1}^4 y_i^2\right)^{1/2}-\pi\sqrt j\right|\le1 .
\end{equation}

\emph{Restricting the range of the curve.}
Use the curve of Denef and Lipshitz described in
\cite[Section~9.1.3]{Poonen2014}, with
$h_i(x)=x\sin(x^{2i-1})$ for $1\le i\le m$. Here $h_1$ supplies
$z$ and $h_{i+1}$ supplies $y_i$. This curve can approach the same
witness point at arbitrarily large arguments. To limit the range of
arguments that can give zeros near that point, choose positive
integers $L,b$ as specified below and set
\begin{equation}\label{eq:encoding-Q}
\begin{aligned}
 S_e(X)&=(L+e^2+\|X\|_2^2)^b,\\
 Q_e(x)&=x^2+\bigl(H_e(h(x))-1\bigr)S_e(h(x))^2,\qquad
 N(x)=1+\sum_{i=1}^4 h_{i+1}(x)^2 .
\end{aligned}
\end{equation}
Each $h_i$ is even and entire, and $h_i,\sin h_i\in\mathcal R$.
Thus $Q_e$ and $N$ have the required form. Differentiation introduces
only polynomial factors and bounded trigonometric factors on the real
line, which proves \eqref{eq:encoding-derivatives}. For $|x|\le1$ we
have $h_1(x)\le1$ and hence $H_e(h(x))\ge4$, so $Q_e(x)\ge x^2+3$.
The same bound holds at every integer multiple of $\pi$, where
$h_1$ vanishes.

If $W_e$ is empty then $H_e>1$ everywhere, proving \textup{(i)}.
If $W_e$ is finite then $\{H_e\le1\}$ lies in finitely many unit
boxes about witness points. A bound for $S_e^2$ on these boxes gives
\textup{(ii)}. More generally, whenever $Q_e(x)<x^2$, rounding gives a
witness and
\[
 x^2\le Q_e(x)+S_e(h(x))^2,\qquad
 \pi\sqrt j\le\sqrt{N(x)-1}+1 .
\]
Under the hypotheses of \textup{(iv)}, the column indices on the tail
are therefore bounded, whereas $S_e(h(x_i))\to\infty$. Finitely many
finite columns would give only finitely many boxes, a contradiction.
In \textup{(v)} the inequalities imply $j\le4M$. From the given list
compute all the witnesses and an integer bound $S_*$ for $S_e$ on
their boxes, using $\pi<4$ and taking $S_*=0$ for an empty list.
Then $x\le1+S_*$.

\emph{A zero in the prescribed column.}
It remains to prove \textup{(iii)}. Given a witness point $X_*$ and
$T\ge2\|X_*\|_\infty+1$, some $t\in[T,T+C_0]$ satisfies
\[
 \|h(t)-X_*\|_\infty\le C_0/T,
\]
where $C_0$ depends only on $m$. Indeed, starting at $t_0=T$,
advance the phase $x^{2i-1}$ by at most $2\pi$ from $x=t_{i-1}$
to attain $h_i(t_i)=(X_*)_i$. The two sine extrema bracket the
target. Thus $0\le t_i-t_{i-1}\le2\pi T^{2-2i}$, and
$t_m-t_i\le2\pi mT^{-2i}$. Since $|h_i'|=O(T^{2i-1})$ throughout
$[T,T+2\pi m]$, taking $t=t_m$ gives the assertion.

Write $A=L+e^2+\|X_*\|_2^2$. On the unit box about $X_*$ we have
$\|\nabla H_e\|_1\le C_1 A^a$ for fixed $a,C_1$, by polynomial
growth of the coefficients and boundedness of sines and cosines.
Fix $b>a+1$ and put $T=A^b/4$. Since $A\ge L$ and
$\|X_*\|_2^2\ge\pi^2(j+n)$, we can choose $L$ uniformly so that
\begin{align*}
 T&\ge\max\{2\|X_*\|_\infty+1,e,j,n\},&
 T+C_0&\le A^b/3,\\
 C_0/T&<1/2,&
 C_0 C_1 A^a/T&<1/4 .
\end{align*}
We can also ensure that $S_e(X)\ge3A^b/4$ on this box, since
$|\|X\|_2^2-\|X_*\|_2^2|/A\le2\sqrt{m/A}+m/A$.
For the resulting $t$ we get $H_e(h(t))<1/2$ and
\[
 Q_e(t)\le \left(\frac19-\frac12\left(\frac34\right)^2\right)A^{2b}<0 .
\]
At the next multiple of $\pi$ the first coordinate of $h$ vanishes,
so $Q_e$ is positive. Let $r$ be the first zero after $t$.
Throughout $[t,r]$ we have $Q_e(x)\le0<x^2$, hence $H_e(h(x))<1$.
Since $\|h(t)-X_*\|_\infty<1/2$, the rounded witness at $t$ is $k$
and remains $k$ up to and including $r$. By
\eqref{eq:encoding-column}, $N(r)\le1+(\pi\sqrt j+1)^2$.
Increasing $C$ if necessary proves \textup{(iii)}.
\end{proof}

\section{Existence and verification of exponential estimates}
\label{sec:rates}

We use each large zero of $Q_e$ to produce an interval whose
crossing time grows at least linearly with its left endpoint.
Making $|f(x)|/|x|$ tend to zero along a sequence would by itself
only rule out estimates with prefactor one.

\subsection{Intervals with long crossing times}

For a fixed c.e. relation $U$ take $Q_e$ from \cref{thm:encoding}.
A zero $r\ge1$ of $Q_e$ gives a point $a\ge r$ with $aQ_e(a)=1$.
Indeed, $xQ_e(x)$ vanishes at $r$ and exceeds one at some larger
argument, so the intermediate value theorem applies. We make the
damping small at $a$ by putting
\begin{equation}\label{eq:slow}
\begin{aligned}
 G_e(x)&=\bigl(1-(xQ_e(x))^2\bigr)^2+2x^2Q_e(x)^4,\\
 D_e(x)&=G_e(x)^m,\qquad f_e(x)=-xD_e(x).
\end{aligned}
\end{equation}
In particular, $G_e(a)=2/a^2$. The two terms of $G_e$ cannot vanish
together. Thus $G_e$ is positive, even and equal to one at zero.
For every positive integer $m$, the field $f_e\in\mathcal R$
satisfies \eqref{eq:promises}.

Choose integers $C,d\ge1$ with
$|G_e'(x)|\le C(1+e+|x|)^d$. Such a bound follows by differentiation
as in \eqref{eq:encoding-derivatives}. Fix $m=d+3$.

\begin{lemma}\label[lemma]{lem:slow}
The following statements hold for \eqref{eq:slow}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $W_e$ is empty, then $E(1,1)$ holds.
\item If $W_e$ is finite, then both $E(1,\lambda_e)$ and $E(K_e,1)$
hold for some $\lambda_e>0$ and $K_e<\infty$.
\item For each $(j,n)\in W_e$ there are $a\ge\max\{1,e,j,n\}$
and $a<b\le2a$ such that
\begin{equation}\label{eq:slow-time}
 \int_a^b\frac{dx}{xD_e(x)}\ge c a ,
\end{equation}
where $c>0$ is a rational constant independent of $e,j,n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding the square gives
\[
 G_e(x)=1+2x^2Q_e(x)^2\bigl(Q_e(x)^2-1\bigr)+x^4Q_e(x)^4 .
\]
Thus $D_e(x)\ge1$ wherever $Q_e(x)\ge1$. This includes $|x|\le1$.
If $W_e$ is empty, then $Q_e(x)>x^2$ everywhere, so $D_e\ge1$
on the entire line. This proves (i) by \cref{prop:linear}.

If $W_e$ is finite, then $Q_e(x)\ge x^2-C_e$. Hence $D_e(x)\ge1$
for $|x|\ge R_e$ with some $R_e\ge1$, and $D_e$ has a positive
minimum $\lambda_e$. This gives $E(1,\lambda_e)$. To keep the rate
equal to one, set $J_e=(1+R_e)^2/\lambda_e$. For $x>0$,
\[
 \frac1{xD_e(x)}\le\frac1x+\frac{J_e}{(1+x)^2}.
\]
Indeed, the second term alone suffices on $[1,R_e]$, and the first
suffices elsewhere. Integrating gives $E(\exp(J_e),1)$ by
\cref{lem:transit}.

For (iii), choose a zero $r\ge\max\{1,e,j,n\}$ by
\cref{thm:encoding} and take $a\ge r$ with $aQ_e(a)=1$.
Put $L=1+C4^d$ and $b=a+1/(La^{d+1})$. Then $b\le2a$, and
$|G_e'(x)|\le La^d$ on $[a,b]$. It follows that
\[
 G_e(x)\le \frac2{a^2}+\frac1a\le\frac3a .
\]
Consequently the crossing time is at least
\[
 \frac{b-a}{2a(3/a)^m}=\frac{a}{2L3^m},
\]
as claimed.
\end{proof}

\subsection{Deciding whether a rate exists}

\begin{theorem}\label{thm:ges}
Deciding GES for $f\in\mathcal R$ is $\Sigma^0_2$-complete even under
\eqref{eq:promises}. The same holds for existence of an estimate
with prefactor one, and for existence of an estimate with rate one.
\end{theorem}

\begin{proof}
The upper bounds follow from \cref{lem:transit}. For hardness take
$W_e=\{(0,n):n\in A_e\}$ with $A_e$ as in \cref{lem:index}.
If $A_e$ is finite, \cref{lem:slow}(ii) gives both estimates.
Otherwise \cref{lem:slow}(iii) gives arbitrarily large $a$ for
which the time from $2a$ to $a$ is at least $ca$. This rules out GES.
\end{proof}

\begin{corollary}\label[corollary]{cor:complete}
Deciding forward completeness from every initial condition is
$\Pi^0_2$-complete for $f\in\mathcal R$. Hardness holds for odd
fields with $f'(0)=1$ and $xf(x)>0$ off zero.
\end{corollary}

\begin{proof}
For each integer $n\ge1$ test whether the solutions from $-n$ and
$n$ both exist through time $n$. The right endpoint of each maximal
interval is lower semicomputable
\cite[Theorem~21]{CollinsGraca2009}, and existence through time $n$
is equivalent to the endpoint being greater than $n$. If all tests
succeed, order preservation and continuation give existence up to
any finite time for any initial state by choosing $n$ large enough.
This proves the upper bound.

Reverse the sign in the family of \cref{thm:ges}. For finite
$A_e$, we have $Q_e(x)\ge1$ on a positive tail, where
$G_e(x)\ge 2x^2$. This makes $\int_1^\infty dx/(xD_e(x))$
finite, giving finite escape. For infinite $A_e$, that integral
diverges by \eqref{eq:slow-time}. Every positive initial state
then has a global solution, and oddness covers the other side.
Apply the infinitude assertion of \cref{lem:index}.
\end{proof}

\subsection{Checking and finding constants}

\begin{theorem}\label{thm:verify}
For each fixed rational $K\ge1$, deciding $E(K,1)$ is
$\Pi^0_1$-complete even under \eqref{eq:promises} and the promise
that $E(K',1)$ holds for some finite $K'$ and a linear ISS gain
exists.
\end{theorem}

\begin{proof}
The upper bound follows from \cref{lem:transit}. Fix a computable
pairing and let $W_{\langle i,n\rangle}$ contain just $(0,n)$ if
machine $i$ halts on empty input, and be empty otherwise. Every
instance satisfies the promises by \cref{lem:slow}(ii) and
\cref{prop:linear}. The rate one is optimal, since differentiating
the flow in the initial state at zero gives $e^{-t}$.

With the relation fixed, choose an integer $n_0\ge2$ so large
that $cn_0>\log(2K)$ in \eqref{eq:slow-time}. Apply the construction
at $e=\langle i,n_0\rangle$. If $i$ never halts then $E(1,1)$
holds. If it halts there is an $a\ge n_0$ for which the time from
$2a$ to $a$ exceeds $\log(2K)$, contradicting $E(K,1)$.
This reduces nonhalting to verification.
\end{proof}

\begin{corollary}\label[corollary]{cor:extract}
On the GES promise, an oracle can uniformly find rational constants
$K,\lambda$ for a valid exponential estimate if and only if it can
decide the halting problem. This remains true under
\eqref{eq:promises}.
\end{corollary}

\begin{proof}
A halting oracle can test each rational candidate by
\eqref{eq:clipped} and search until it finds a valid one.
Conversely, let $W_i$ contain only $(0,n)$ if machine $i$ first
halts at step $n$, and be empty if it never halts. All instances
are GES. Given any valid constants, compute an integer
$T>\log(2K)/(c\lambda)$, with $c$ fixed by \eqref{eq:slow-time}
for this relation. If $i$ halts at step $n$, then for some
$a\ge n$ we have $cn\le ca\le\log(2K)/\lambda$. Thus it suffices
to simulate $i$ for $T$ steps.
\end{proof}

\section{Input-to-state stability under an exponential estimate}
\label{sec:forcing}

In the preceding construction a solution could spend arbitrarily long
crossing a short interval. We now bound the total delay over the whole
line. A constant input can still hold the state at a point where the
restoring force is small, however quickly the unforced solution crosses
the interval containing it.

\subsection{A common bound on the transit time}

Fix a rational $K>1$. For a fixed computably enumerable relation on
triples $(e,j,n)$, take $Q_e,N$ and the derivative exponent $d$ from
\cref{thm:encoding}. Choose an odd integer $m>2d+6$ and put
$v(x)=\sin(x^m)$. For $a\in\{1,2\}$ let $N_1=N$ and $N_2=1$.
With an integer $R\ge32$ and $C_R=2R^2$, define
\begin{equation}\label{eq:forcing-damping}
\begin{aligned}
 D_{e,a}(x)&=x^2Q_e(x)^2+(1+x^2)(1-x^2v(x)^{4a})^2
                  +C_R N_a(x)v(x)^2,\\
 g_{e,a}(x)&=-xD_{e,a}(x).
\end{aligned}
\end{equation}
The last two terms of $D_{e,a}$ cannot vanish together. Thus $D_{e,a}$
is positive, even and equal to one at zero. Both families belong to
$\mathcal R$ and satisfy \eqref{eq:promises}.

The middle term vanishes at positive $x$ with $xv(x)^{2a}=1$. At
such a point the last term contributes $C_R N(x)$ to the magnitude of
the drift for $a=1$ and $C_R\sqrt{x}$ for $a=2$. The first choice
will detect an infinite column. The second will force ISS but allow
the ratio $|g_{e,2}(x)|/x$ to approach zero.

\begin{lemma}\label[lemma]{lem:forcing-transit}
One can choose $R$ effectively from $K$ so that every $g_{e,a}$
satisfies $E(K,1)$.
\end{lemma}

\begin{proof}
Write $D=D_{e,a}$. By symmetry and \cref{lem:transit}, it suffices
to prove
\begin{equation}\label{eq:forcing-delay}
  \int_0^\infty \bigl(D(x)^{-1}-1\bigr)_+\,\frac{dx}{x}<\log K .
\end{equation}
Indeed, this integral bounds the excess over $\log(b/c)$ of the
transit time from $b$ to $c$ for every $0<c<b$. On $[0,R]$ we have
$D\ge1-2x^2v^{4a}+C_Rv^2\ge1$, so this interval contributes nothing.

On $[r,2r]$ with $r\ge R$ put $\theta=x^m$, $\alpha=1/(2a)$ and
$Y=x^\alpha|\sin\theta|$. The integrand vanishes outside
\[
  |1-Y^{4a}|<1/r,
\]
since $Y^{4a}=x^2v^{4a}$. Inside this set,
$|1-Y|<1/r$ and $|\sin\theta|\le(1+1/r)r^{-\alpha}<1/2$.
Also $xv^{2a}>1/2$, so
\[
 D\ge C_R v^2\ge C_R(4r)^{-1/a}\ge r^{-2\alpha}.
\]
Consider the part of each quarter-period $[k\pi/2,(k+1)\pi/2]$
where $|\sin\theta|\le1/2$. In its interior the derivative of $Y$
has constant sign and magnitude at least $r^\alpha/2$. In fact the
term from differentiating the sine has magnitude at least
$\sqrt{3}\,x^\alpha/2$, whereas the other term has magnitude at most
$\alpha x^\alpha/(m\theta)$. Thus the exceptional set has length at
most $4r^{-1-\alpha}$ in $\theta$ per quarter-period.

Divide $[r^m,(2r)^m]$ into $J$ consecutive intervals of length
$2\pi$, truncating the last as needed. Each meets at most six
quarter-periods. Since $dx/x=d\theta/(m\theta)$, we obtain
\begin{align*}
 \int_r^{2r} (D^{-1}-1)_+\,\frac{dx}{x}
 &\le \frac{24r^{\alpha-1}}{m}
       \sum_{k=0}^{J-1}\frac{1}{r^m+2\pi k}\\
 &\le 24r^{\alpha-1}
       \left(\frac{1}{mr^m}+\frac{\log 2}{2\pi}\right)
 \le \frac{6}{\sqrt r}.
\end{align*}
The second inequality uses integration after the first summand.
Summing over $r=2^i R$ for $i\ge0$ proves \eqref{eq:forcing-delay}
once $6/((1-2^{-1/2})\sqrt R)<\log K$. Such an integer $R$ can
be found by strict comparison.
\end{proof}

We fix this $R$ for both families. We will use the following estimate
at each root $r\ge\max\{1,e\}$ of $Q_e$. Advancing the phase $x^m$
by at most $2\pi$ gives a point $s$ with
\begin{equation}\label{eq:forcing-point}
   sv(s)^{2a}=1,\qquad
   0\le s-r\le \frac{2\pi}{m}r^{1-m}.
\end{equation}
Indeed, the phase interval contains both a zero of $v$ and a point
where $|v|=1$. Since $s\le2r$ and $e\le r$, the derivative bound
\eqref{eq:encoding-derivatives} gives, with $B=2\pi C4^d/m$,
\begin{equation}\label{eq:forcing-change}
 |Q_e(s)|+|N(s)-N(r)|\le B r^{d+1-m}.
\end{equation}

\subsection{Detecting an infinite column}

The next lemma also records the quantitative information needed to
compute gains. Write $W_e$ for the set of pairs $(j,n)$ in the
relation at parameter $e$.

\begin{lemma}\label[lemma]{lem:column}
For any fixed computably enumerable relation as above, the family
$g_e=g_{e,1}$ satisfies \eqref{eq:promises} and $E(K,1)$.
The system $\dot x=g_e(x)+u$ is ISS if and only if each column
$W_{e,j}$ is finite. Moreover,
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an effective integer $A\ge1$ such that each
$(j,n)\in W_e$ gives a point $s\ge n$ with $|g_e(s)|\le A(1+j)$.
\item Given $e$, an integer $M\ge1$ and a complete finite list of the
pairs in $W_e$ with $j\le8M$, one can compute an integer bound on
$|x|$ for all $x$ with $|g_e(x)|<M$.
\end{enumerate}
\end{lemma}

\begin{proof}
The nominal estimate follows from \cref{lem:forcing-transit}.
For $(j,n)\in W_e$, take the root $r\ge\max\{1,e,n\}$ of $Q_e$
from \cref{thm:encoding}, with $N(r)\le C(1+j)$.
At the point $s$ in \eqref{eq:forcing-point} with $a=1$ we have
\[
 |g_e(s)|=s^3Q_e(s)^2+C_R N(s)
 \le 8 B^2 r^{2d+5-2m}+C_R\bigl(C(1+j)+B r^{d+1-m}\bigr).
\]
Both exponents are negative, which proves (i). If a column $j$ is
infinite, the corresponding $s$ are unbounded while the forces are
bounded by $A(1+j)$. By \cref{prop:iss}, ISS fails. In fact the
single constant input $u=A(1+j)$ gives arbitrarily large equilibria.
For each such $s$, choose $y>s$ with $v(y)=0$ and $y>u$. Then
$-g_e(y)\ge y(1+y^2)>u$, so $-g_e$ attains $u$ on $[s,y]$.

Conversely, suppose $x\ge8(M+1)$ and $|g_e(x)|<M$. Each term in
$xD_{e,1}(x)$ is nonnegative. The first two give $|Q_e(x)|<1$
and $|1-x^2v^4|<1/2$. Thus $xv^2>1/2$, and the last term gives
$N(x)<2M$. If $|g_e(x)|<M$ at arbitrarily large positive $x$,
\cref{thm:encoding}\textup{(iv)} gives an infinite column. Thus
when every column is finite, oddness gives $|g_e(x)|\to\infty$ as
$|x|\to\infty$, and \cref{prop:iss} gives ISS. Applying
\cref{thm:encoding}\textup{(v)} with threshold $2M$ and increasing
the resulting bound to at least $8(M+1)$ proves (ii).
\end{proof}

\begin{theorem}\label{thm:iss}
For every fixed rational $K>1$, deciding ISS for $\dot x=f(x)+u$
with $f\in\mathcal R$ is $\Pi^0_3$-complete even under
\eqref{eq:promises} and $E(K,1)$. Under $E(1,1)$ the system is
always ISS with gain $\gamma(U)=U$.
\end{theorem}

\begin{proof}
The upper bound follows from \cref{prop:iss}. Apply \cref{lem:column}
to the enumeration of pairs in \cref{lem:index} to reduce finiteness
of every column to ISS. For $K=1$, differentiating the nominal
estimate at time zero gives $xf(x)\le-x^2$ for $x\ne0$.
The gain follows from \cref{prop:linear}.
\end{proof}

\subsection{Deciding whether a linear gain exists}

We now supply a nonlinear gain for every instance and ask whether
some linear gain works.

\begin{theorem}\label{thm:linear}
For every fixed rational $K>1$, existence of a linear ISS gain for
$\dot x=f(x)+u$ with $f\in\mathcal R$ is $\Sigma^0_2$-complete even
under \eqref{eq:promises}, $E(K,1)$ and the estimate
\begin{equation}\label{eq:forcing-quadratic}
 |x(t)|\le K e^{-t/2}|x(0)|+2U+4U^2,\qquad U=\|u\|_\infty .
\end{equation}
\end{theorem}

\begin{proof}
By \cref{prop:linear} it suffices to prove hardness. Encode the
finiteness problem in \cref{lem:index} by placing all entries in
column zero. Take $f=g_{e,2}$, which satisfies $E(K,1)$ by
\cref{lem:forcing-transit}.

Write $D=D_{e,2}$. For $0\le x\le R$ we have $D\ge1$. For $x\ge R$
with $xv^4\le1/2$, the middle term of \eqref{eq:forcing-damping}
is at least $9(1+x^2)/16\ge1$. If $xv^4>1/2$ then
$xD\ge C_R\sqrt{x/2}$. Consequently
\[
   xD(x)\ge\min\{x,\sqrt x\}\qquad(x\ge0).
\]
For $x\ge 2U+4U^2$ both entries of the minimum are at least $2U$.
Oddness and \cref{lem:comparison} give \eqref{eq:forcing-quadratic}.

If the encoded set is finite, $Q_e(x)\ge x^2-C_e$ by
\cref{thm:encoding}. Hence $D(x)\to\infty$ as $|x|\to\infty$,
and continuity and positivity give $\inf D>0$. If the set is
infinite, take roots $r\to\infty$ of $Q_e$ and apply
\eqref{eq:forcing-point} and \eqref{eq:forcing-change} with $a=2$.
Then
\[
 D(s)=s^2Q_e(s)^2+C_R/\sqrt{s}
      \le 4 B^2 r^{2d+4-2m}+C_R/\sqrt{s}\longrightarrow0.
\]
By \cref{prop:linear}, a linear gain exists exactly in the finite case.
\end{proof}

\section{Computing an input-to-state gain}\label{sec:gains}

Every globally exponentially stable equation has some rational
constants for its exponential estimate. \Cref{cor:extract} concerns
the difficulty of finding them uniformly. A gain is a function, and
even a single equation can have no computable gain.

We use the usual representation of a real number $s$ by rationals
$q_i$ with $|q_i-s|\le2^{-i}$. Computing a continuous function means
transforming any such name of an argument into a name of its value.
An oracle $X\subseteq\N$ \emph{computes a gain} if some algorithm
with oracle $X$ computes a function $\gamma$ for which
\eqref{eq:iss} holds with some $\beta$. We do not require the
algorithm to supply $\beta$. When we say that every gain computes
a set, it will suffice to use approximations to the values at
positive integers.

\subsection{An effective bound at infinity}

The condition $p(r)\to\infty$ allows us to bound the radii where
the restoring force is below a given level. The next lemma identifies
the information required to compute a gain.

\begin{lemma}\label[lemma]{lem:modulus}
Let $f\in\mathcal R$ satisfy \eqref{eq:inward}. For any oracle $X$,
the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X$ computes an ISS gain.
\item $X$ computes a function $B\colon\N_{>0}\to\N$ such that
\begin{equation}\label{eq:tail}
            r\ge B(n)\quad\Longrightarrow\quad p(r)\ge n .
\end{equation}
\end{enumerate}
Under $E(K,1)$, the gain constructed from $B$ works with
$\beta(r,t)=K e^{-t/2}r$.
\end{lemma}

\begin{proof}
For (i) to (ii), compute an integer $B(n)>\gamma(n)$. If $p(r)<n$,
choose the side attaining the minimum. By \eqref{eq:holding},
$r\le\gamma(p(r))<B(n)$.

Conversely, we construct a continuous increasing gain satisfying
\eqref{eq:threshold}. We have to control it both at infinity and
near zero. Put $R_0=1+B(2)$ and $r_i=2^{-i}R_0$ for $i\ge0$.
Choose positive rationals $\delta_i$ successively so that
\[
 \delta_0<1,\qquad \delta_{i+1}<\delta_i/2,\qquad
 p(r)>2\delta_i\quad (r_i\le r\le R_0).
\]
This is effective by strict positivity on the compact intervals.
For each integer $n\ge1$ choose an integer $b_n$ greater than both
$2R_0$ and $B(2n+2)$, making the sequence strictly increasing.
Interpolate linearly between successive points of the graph given by
\[
 \gamma(0)=0,\qquad
 \gamma(\delta_i)=2r_i\quad(i\ge0),\qquad
 \gamma(n)=b_n\quad(n\ge1).
\]
This defines a function in $\mathcal K_\infty$. It is computable
relative to $X$. Indeed, replacing the part on $[0,\delta_i]$ by
the chord from the origin incurs a uniform error at most $2r_i$.
On any bounded input interval this gives finite rational polygonal
approximations with a known error. A rational upper bound for the
argument is available from its first approximation.

To verify \eqref{eq:threshold}, suppose $r\ge\gamma(U)$. The case
$U=0$ follows from $p\ge0$.
For $\delta_{i+1}\le U\le\delta_i$ we have
$r\ge2r_{i+1}=r_i$. Up to $R_0$ the choice of $\delta_i$ gives
$p(r)\ge2U$, and beyond $R_0$ we have $p(r)\ge2$.
For $\delta_0\le U\le1$ we already have $r\ge R_0$.
For $n\le U\le n+1$, $n\ge1$, we have
$r\ge b_n>B(2n+2)$, so $p(r)\ge2n+2$. This proves the assertion
by \cref{lem:comparison}.
\end{proof}

In particular, the halting problem suffices to compute a gain
uniformly on the ISS promise. For each $n$ search for an integer
$R$ for which no rational $r\ge R$ has $p(r)<n$. The existence of
a counterexample is c.e., and continuity ensures that testing
rational points suffices.

\subsection{The information contained in every gain}

\begin{theorem}\label{thm:degree}
Fix a rational $K>1$ and a standard enumeration $(A_e)$ of the
c.e. subsets of $\N$. There is a fixed family $g_e\in\mathcal R$
satisfying \eqref{eq:promises}, $E(K,1)$ and ISS such that for every
$e$ and every oracle $X$,
\begin{equation}\label{eq:degree}
 X\text{ computes an ISS gain for }g_e
 \quad\Longleftrightarrow\quad A_e\le_T X .
\end{equation}
Here $A_e\le_T X$ means that $X$ decides membership in $A_e$.
Both conversions are uniform in $e$ given the respective oracle
procedures for a gain or for membership in $A_e$.
\end{theorem}

\begin{proof}
Let $(j,n)\in W_e$ exactly when $j$ first enters $A_e$ at stage
$n$ of its enumeration. The relation on triples is computable and
each column contains at most one entry. Apply \cref{lem:column}.
Every resulting system is ISS.

Suppose $j$ enters at stage $n$. By \cref{lem:column}(i), there
is some $s\ge n$ with $|g_e(s)|\le A(1+j)$ for a fixed positive
integer $A$. Every gain satisfies
\begin{equation}\label{eq:stage}
 n\le s\le\gamma(|g_e(s)|)\le\gamma(A(1+j)).
\end{equation}
Given $j$, compute an integer strictly above the last value and
simulate the enumeration through that stage. If $j$ has not entered,
it never will. This proves the forward implication.

For the converse, given $M\ge1$, decide membership in $A_e$ for
$j\le8M$. For each positive answer, wait for the first entry and
record its stage. This gives the complete list required by
\cref{lem:column}(ii). Increase the resulting integer bound by
one to obtain $B(M)$ in \eqref{eq:tail}. Now apply
\cref{lem:modulus}.
\end{proof}

Taking $A_e$ to be the halting set gives a single ISS system for
which no gain is computable. In fact, \eqref{eq:stage} rules out
even a computable majorant on the positive integers for any gain of
this system. More generally, \cref{thm:degree} realizes every c.e.
Turing degree as the least degree of an oracle that computes a gain.

\begin{theorem}\label{thm:computable}
Existence of a computable ISS gain for $f\in\mathcal R$ is
$\Sigma^0_3$-complete. Hardness holds for every fixed rational
$K>1$ under \eqref{eq:promises}, $E(K,1)$ and ISS.
\end{theorem}

\begin{proof}
By \cref{lem:modulus} we need \eqref{eq:inward} and a program
computing a total function $B$ as in \eqref{eq:tail}. For a given
program, totality on positive integers is $\Pi^0_2$. A violation
can be enumerated by finding a halted output $B(n)$ and a rational
$r\ge B(n)$ with $p(r)<n$. Thus the conjunction of totality and
absence of violations is $\Pi^0_2$. Quantifying over the program
and including the $\Pi^0_2$ sign condition gives a $\Sigma^0_3$
predicate. For hardness, take $X=\varnothing$ in
\cref{thm:degree} and use the last assertion of \cref{lem:index}.
\end{proof}

\section{Bounds on the drift and its derivative}\label{sec:growth}

The constructions in \cref{sec:forcing} use drifts of large magnitude
with rapidly varying derivatives. We now separate these two features.
A bound on the derivative in either direction suffices for GES to
imply a linear gain. A linear growth bound on the drift still allows
all three hardness results for gains and ISS.

\subsection{A bound on one side of the derivative}

\begin{proposition}\label[proposition]{prop:one-sided}
Suppose $f$ is continuously differentiable and $E(K,\lambda)$
holds with $K\ge1$ and $\lambda>0$. If either $f'\le L$ everywhere or $f'\ge-L$ everywhere for a
constant $L>0$, then a linear ISS gain is
\[
 \gamma(U)=\frac{2(e^{LT}-1)}{L}\,U,\qquad
 T=\frac{\log(2K)}{\lambda}.
\]
\end{proposition}

\begin{proof}
Fix either sign and write $q=p_\sigma$. If $f'\le L$, then
$q'\ge-L$ and $q(y)\le q(r)+L(r-y)$ for $r/2\le y\le r$.
The halving bound gives
\[
 T\ge\int_{r/2}^r\frac{dy}{q(y)}
   \ge\frac1L\log\left(1+\frac{Lr}{2q(r)}\right).
\]
If $f'\ge-L$, use $q(y)\le q(r)+L(y-r)$ on $[r,2r]$ to obtain
the same inequality with $Lr/q(r)$ in place of $Lr/(2q(r))$.
Rearrange and apply \cref{prop:linear}.
\end{proof}

In particular, for any GES drift without a linear gain, $f'$ must
be unbounded both above and below. The globally Lipschitz case also
follows from the higher-dimensional result of Guiver and Logemann
\cite[Theorem~3.4]{GuiverLogemann2023}.

\subsection{Entire fields of at most linear growth}

For the next result we adjoin the exponential function to the input
operations. More precisely, we allow finite expressions in integer
constants and $x$ formed using addition, subtraction, multiplication,
sine and exponential, with $f(0)=0$ promised. They are entire and
still admit computable bounds for values and derivatives on compact
intervals. The upper bounds of \cref{sec:tests,sec:gains} therefore
continue to hold.

\begin{theorem}\label{thm:growth}
Fix a rational $K>1$. In this enlarged class the conclusions of
\cref{thm:iss,thm:degree,thm:computable} hold under the additional
promise $|f(x)|\le|x|$ for all $x$. The linear-gain result of
\cref{thm:linear} also holds with the supplied gain $4U+16U^2$
in place of $2U+4U^2$.
\end{theorem}

\begin{proof}
For either damping $D=D_{e,a}$ in \eqref{eq:forcing-damping},
replace $D(x)$ by
\[
 F(x)=1-(1-e^{-x^2})^\ell e^{-D(x)}
\]
and use $\widetilde g(x)=-xF(x)$. Here $\ell$ is a positive integer
to be chosen uniformly. We have $F(0)=1$, $F$ is even and
\begin{equation}\label{eq:bounded-damping}
 0<\frac{D}{1+D}\le 1-e^{-D}\le F\le1,\qquad
 F\le D+\ell e^{-x^2}.
\end{equation}
The last bound follows by splitting off $1-e^{-D}$ and applying
Bernoulli's inequality. Thus the new field satisfies
\eqref{eq:promises} and the growth bound.

\emph{Preserving the rate.}
We show that $\int_0^\infty (F^{-1}-1)\,dx/x<\log K$.
On a tail we use $F^{-1}-1\le D^{-1}$. In the proof of
\cref{lem:forcing-transit}, on $[r,2r]$ replace the exceptional
set by $|1-Y^{4a}|<r^{-3/4}$. Outside it $D\ge r^{1/2}$.
For $r\ge32$ the same derivative bound applies inside, since
$(1+r^{-3/4})r^{-1/4}<1/2$. The exceptional phase length per
quarter-period is at most $4r^{-3/4-\alpha}$, and
$D\ge r^{-2\alpha}$ there. The same sum over periods gives
\[
 \int_r^{2r}\frac{dx}{xD(x)}
 \le r^{-1/2}\log 2+6 r^{\alpha-3/4}\le 7r^{-1/4}.
\]
Choose $T\ge R$ so that the dyadic sum starting at $T$ is below
$(\log K)/2$. On $[0,T]$ we have $F\ge e^{-T^2}$ and
\[
 F^{-1}-1\le e^{T^2}(1-e^{-T^2})^{\ell-1}x^2.
\]
Taking $\ell$ sufficiently large makes the remaining integral
smaller than $(\log K)/2$. This proves $E(K,1)$.

\emph{Preserving the gains.}
Write $g(x)=-xD(x)$. For $x\ge0$, \eqref{eq:bounded-damping} gives
\begin{equation}\label{eq:force-comparison}
 \tfrac12\min\{x,|g(x)|\}\le|\widetilde g(x)|
       \le |g(x)|+\ell .
\end{equation}
Hence the two restoring forces tend to infinity together. Moreover,
at the points used in \cref{lem:column}(i) the bound $A(1+j)$
can be replaced by $(A+\ell)(1+j)$. If $B$ satisfies
\eqref{eq:tail} for $g$, then $M\mapsto\max\{2M,B(2M)\}$ does so
for $\widetilde g$. These two observations give both implications
in \cref{thm:degree} for the new family and thus also the lower
bound of \cref{thm:computable}.

For $a=2$, \eqref{eq:force-comparison} gives
$|\widetilde g(x)|\ge\frac12\min\{x,\sqrt{x}\}$ on the positive ray.
Apply \cref{lem:comparison} with $\gamma(U)=4U+16U^2$.
In the finite case $\inf D>0$ implies $\inf F>0$.
In the infinite case $D(s)\to0$ along the sequence $s\to\infty$
in \cref{thm:linear}, so $F(s)\to0$ by \eqref{eq:bounded-damping}.
This proves the remaining assertion.
\end{proof}

\subsection{Deciding exponential stability given an ISS estimate}

We finally reverse the question. Suppose we know an ISS estimate
and a global Lipschitz constant. Can we decide GES? We give a
negative answer for real analytic expressions allowing division
and the natural logarithm. Here $f(0)=0$ and all operations must be defined on
the entire real line. This is a promise on the input. On any
compact interval one can certify the required nonvanishing and
positivity in the order in which the operations occur, so the
transit test still gives a $\Sigma^0_2$ upper bound.

\begin{theorem}\label{thm:lipschitz}
For expressions formed from integer constants and $x$ by arithmetic,
sine and logarithm, deciding GES is $\Sigma^0_2$-complete even for
odd real analytic fields with $f'(0)=-1$, $-1\le f'(x)<0$ and the
common estimate
\[
 |x(t)|\le |x_0|\exp\left(-\frac{t}{2(1+\sqrt{|x_0|})}\right)
              +4U+4U^2,\qquad U=\|u\|_\infty.
\]
\end{theorem}

\begin{proof}
Take $Q_e$ for the finiteness problem in \cref{thm:ges}. We slow
down its argument so that the variation of the damping over a factor
of two in the state is small. Put
\[
 y=y_e(x)=\log(1+c_e\log(1+x^2)),\qquad
 \phi(y)=\frac{y^2}{1+y^2+Q_e(y)^2},\qquad
 f_e(x)=-x(1-\phi(y)).
\]
Choose $0<c_e\le1/4$ rational so that for all $y\ge0$,
\[
 2c_e e^{-y}(1+y^2)|\phi'(y)|\le\tfrac12,\qquad
 4c_e e^{-y}|Q_e(y)Q_e'(y)|\le1.
\]
Such a choice is effective. The denominators in $\phi'$ are at
least one and its numerator, $Q_e$ and $Q_e'$ have polynomial
majorants in $e,y$ with nonnegative integer coefficients.
Use $\exp(-y)y^k\le k!$ for each monomial. In particular $c_e$
can be the reciprocal of a fixed positive polynomial in $e$.

Since $0\le xy_e'(x)\le2c_e e^{-y}$ and
$1-\phi(y)\ge1/(1+y^2)$, we obtain
\[
 -f_e'(x)=1-\phi(y)-xy_e'(x)\phi'(y)
               \ge \frac{1}{2(1+y^2)}.
\]
For $y>0$ logarithmic differentiation gives
\[
 \frac{\phi'(y)}{\phi(y)}
 =\frac{2(1+Q_e(y)^2)}{y(1+y^2+Q_e(y)^2)}
   -\frac{2Q_e(y)Q_e'(y)}{1+y^2+Q_e(y)^2}
 \ge-2|Q_e(y)Q_e'(y)|.
\]
Thus $-xy_e'(x)\phi'(y)\le\phi(y)$, giving $-f_e'\le1$.
At zero $f_e'(0)=-1$.

For $r=|x|$, the inequality $\log(1+v)\le\sqrt v$ for $v\ge0$
gives
\[
 y^2\le c_e\log(1+r^2)\le 2c_e\log(1+r)\le\sqrt r.
\]
Consequently $|f_e(x)|\ge r/(1+\sqrt r)$. For $r\ge4U+4U^2$
the right side is at least $2U$ by monotonicity and
$1+2U\ge2\sqrt{U+U^2}$. While $|x(t)|>4U+4U^2$ the magnitude
decreases at a rate at least $|x(t)|/(2(1+\sqrt{|x_0|}))$.
The interval of radius $4U+4U^2$ is invariant, which gives the
stated ISS bound.

In the finite case $Q_e(y)\ge y^2-C_e$, hence $\phi(y)\to0$ at
infinity. The positive function $1-\phi$ has a positive lower bound,
which gives GES. In the infinite case choose $x_i>0$ with
$y_e(x_i)$ equal to roots of $Q_e$ tending to infinity. This is
possible because $y_e$ maps $[0,\infty)$ onto itself. Since $-f_e$
is increasing on the positive ray, the time from $x_i$ to $x_i/2$
is at least
\[
 \frac{x_i}{2|f_e(x_i)|}=\frac{1+y_e(x_i)^2}{2}\longrightarrow\infty .
\]
Thus GES holds exactly in the finite case.
\end{proof}

\section{Discussion and open questions}\label{sec:discussion}

One can see the distinction between a rate and a gain without the
arithmetic encoding. Fix a rational $K>1$ and take $R$ as in
\cref{lem:forcing-transit}. For $a=1,2$ consider
\[
 f_a(x)=-x\bigl((1+x^2)(1-x^2\sin^{4a} x)^2+2R^2\sin^2 x\bigr).
\]
Both fields satisfy $E(K,1)$. Indeed, the proof of
\cref{lem:forcing-transit} uses only the last two terms of
\eqref{eq:forcing-damping} and holds with $m=1$. At arbitrarily
large $s>0$ we have $s\sin^{2a}s=1$, by taking successive zeros
and maxima of $|\sin s|$. For $a=1$, the input $2R^2$ holds
the solution at every such $s$, so ISS fails. For $a=2$, the
same argument as in \cref{thm:linear} gives the gain $2U+4U^2$,
while $|f_2(s)|/s=2R^2/\sqrt{s}$ rules out a linear gain.

These examples use one sine. The reductions in
\crefrange{sec:encoding}{sec:gains} use many phases and nested
sines to select the intervals where the restoring force is small.
We leave three questions open. Throughout, assume \eqref{eq:promises}.

\paragraph{1. Exponential stability with two phases.}
For $f\in\Z[x,\sin x,\sin(x^2)]$, can one decide GES?
By \cref{lem:transit}, it suffices to decide whether the time to
cross $[r,2r]$ stays bounded as $r\to\infty$.

\paragraph{2. Input-to-state stability with two phases.}
In the same ring, given $E(2,1)$, can one decide ISS?
Here one must decide whether $|f|$ returns below some fixed level
at arbitrarily large radii. The width of each such interval can
be arbitrarily small.

\paragraph{3. Exponential stability given an ISS estimate.}
For the original ring $\mathcal R$, does deciding GES remain
$\Sigma^0_2$-complete when ISS is promised? Can the reduction
supply a common ISS estimate? The construction in
\cref{thm:lipschitz} uses logarithms to make the damping vary
slowly over large intervals.

\paragraph{Use of AI.}
OpenAI Codex assisted in developing the proofs, reviewing the
literature and drafting the manuscript. Its contributions included
the constructions controlling transit times and restoring forces,
the reductions for computable gains and the analysis of growth
and derivative bounds. We also used Codex to develop and check
the Lean proofs.

\paragraph{Lean formalization.}
We formalized the five classifications in \cref{tab:results},
the oracle characterizations in \cref{cor:extract,thm:degree}
and the extensions in \cref{sec:growth} in Lean~4. The proofs
incorporate the polynomial single-fold representation
theorem~\cite{SingleFold2026}. The
\href{https://github.com/j49liu/deciding-ges-iss-on-the-real-line/blob/fea79c1c98982fb87045b1710254c336fe715753/THEOREMS.md}{theorem guide}
links each result to its Lean statement. The sources and verification
instructions are available at\\
\url{https://github.com/j49liu/deciding-ges-iss-on-the-real-line}
(commit \texttt{fea79c1}).

\bibliographystyle{abbrv}
\bibliography{refs}

@inproceedings{DaCostaDoria1993,
  author = {da Costa, Newton C. A. and Doria, Francisco A.},
  title = {On {Arnol'd}'s {Hilbert} symposium problems},
  booktitle = {Computational Logic and Proof Theory},
  series = {Lecture Notes in Computer Science}, volume = {713},
  pages = {152--158}, publisher = {Springer}, year = {1993},
  doi = {10.1007/BFb0022563}}

@misc{Korda2026,
  author = {Korda, Milan},
  title = {{Lyapunov} stability of polynomial vector fields is undecidable},
  howpublished = {\href{https://arxiv.org/abs/2609.22058v2}{arXiv:2609.22058v2}}, year = {2026}}

@article{Laczkovich2003,
  author = {Laczkovich, Mikl{\'o}s},
  title = {The removal of $\pi$ from some undecidable problems involving elementary functions},
  journal = {Proc. Amer. Math. Soc.}, volume = {131}, number = {7},
  pages = {2235--2240}, year = {2003},
  doi = {10.1090/S0002-9939-02-06753-9}}

@article{Laczkovich2025,
  author = {Laczkovich, Mikl{\'o}s},
  title = {{Schanuel}'s conjecture and the roots of elementary functions},
  journal = {Elem. Math.}, volume = {80},
  pages = {109--119}, year = {2025}, doi = {10.4171/EM/532}}

@misc{Marks2024,
  author = {Marks, Andrew},
  title = {Computability theory},
  howpublished = {Lecture notes, February 25},
  year = {2024}, note = {\url{https://math.berkeley.edu/~marks/notes/computability_notes_v1.pdf}}}

@misc{SingleFold2026,
  author = {{OpenAI}},
  title = {Single-fold {Diophantine} representations},
  howpublished = {Preprint, September 24},
  year = {2026},
  note = {\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Single-fold-Diophantine-representations-September-24-2026/build/main.tex}{Electronic text},
          \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/SingleFold/Main.lean}{Lean proof}}}

@incollection{Poonen2014,
  author = {Poonen, Bjorn},
  title = {Undecidable problems: A sampler},
  editor = {Kennedy, Juliette},
  booktitle = {Interpreting {G\"odel}: Critical Essays},
  pages = {211--241}, publisher = {Cambridge University Press}, year = {2014},
  note = {Section references follow the \href{https://math.mit.edu/~poonen/papers/sampler.pdf}{author's version}}}

@article{Richardson1968,
  author = {Richardson, Daniel},
  title = {Some undecidable problems involving elementary functions of a real variable},
  journal = {J. Symbolic Logic}, volume = {33}, number = {4},
  pages = {514--520}, year = {1968}, doi = {10.2307/2271358}}

@misc{ShevchenkoLiuLiu2026,
  author = {Shevchenko, Ivan O. and Liu, Jun and Liu, Xinzhi},
  title = {Global asymptotic stability of homogeneous polynomial vector fields is undecidable},
  howpublished = {\href{https://arxiv.org/abs/2610.12434v2}{arXiv:2610.12434v2}}, year = {2026}}

@misc{LiuLine2026,
  author = {Liu, Jun},
  title = {Deciding stability on the real line},
  howpublished = {\href{https://hexagonmath.org/abs/2612.07814}{Hexagon 2612.07814v1}},
  year = {2026}}

@misc{KordaSupplement2026,
  author = {Korda, Milan},
  title = {Supplementary material for {Lyapunov} stability of polynomial vector fields is undecidable: Dimension five, global asymptotic stability, and the planar case},
  howpublished = {\href{https://homepages.laas.fr/mkorda/arnold_supplement.pdf}{Supplement}}, month = sep, year = {2026}}

@article{CollinsGraca2009,
  author = {Collins, Pieter and Gra{\c c}a, Daniel S.},
  title = {Effective computability of solutions of differential inclusions: The ten thousand monkeys approach},
  journal = {J. Universal Comput. Sci.},
  volume = {15}, number = {6}, pages = {1162--1185}, year = {2009}}

@article{GuiverLogemann2023,
  author = {Guiver, Chris and Logemann, Hartmut},
  title = {The exponential input-to-state stability property: Characterisations and feedback connections},
  journal = {Math. Control Signals Systems}, volume = {35},
  number = {2}, pages = {375--398}, year = {2023},
  doi = {10.1007/s00498-023-00344-7}}

@article{HuangEtAl2005,
  author = {Huang, Shoudong and James, Matthew R. and Ne{\v s}i{\'c}, Dragan and Dower, Peter M.},
  title = {Analysis of input-to-state stability for discrete time nonlinear systems via dynamic programming},
  journal = {Automatica}, volume = {41}, number = {12},
  pages = {2055--2065}, year = {2005}, doi = {10.1016/j.automatica.2005.07.005}}

@article{SarkansLogemann2015,
  author = {Sarkans, E. and Logemann, Hartmut},
  title = {Input-to-state stability of {Lur'e} systems},
  journal = {Math. Control Signals Systems}, volume = {27}, number = {4},
  pages = {439--465}, year = {2015}, doi = {10.1007/s00498-015-0147-0}}

@article{Sontag2022,
  author = {Sontag, Eduardo D.},
  title = {Remarks on input to state stability of perturbed gradient flows, motivated by model-free feedback control learning},
  journal = {Systems Control Lett.}, volume = {161},
  pages = {105138}, year = {2022}, doi = {10.1016/j.sysconle.2022.105138}}

@article{SontagWang1995,
  author = {Sontag, Eduardo D. and Wang, Yuan},
  title = {On characterizations of the input-to-state stability property},
  journal = {Systems Control Lett.}, volume = {24},
  pages = {351--359}, year = {1995}}
\end{document}